\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,top=0.97in,bottom=0.87in,left=0.91in,right=0.91in,headheight=23pt,headsep=10pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathpazo}
\usepackage[scaled=.91]{helvet}

\usepackage{microtype,graphicx,booktabs,xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{172F44}
\definecolor{teal}{HTML}{006C68}
\definecolor{quiet}{HTML}{486275}
\definecolor{rulecolor}{HTML}{B6C8CF}
\usepackage[unicode,colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
  pdftitle={Simple Venn diagrams of six congruent rectangles},
  pdfauthor={Joshua Wicoff},
  pdfsubject={Open Inquiry, mathematics preprint v1.0, 26 December 2026. Research directed by Joshua Wicoff with OpenAI GPT models.}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecolor}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{first}{\fancyhead{}\renewcommand{\headrule}{}}
\titleformat{\section}{\color{ink}\sffamily\bfseries\fontsize{15}{18}\selectfont}{\thesection}{0.65em}{}
\titlespacing*{\section}{0pt}{9pt}{4pt}
\newcommand{\lead}[1]{{\sffamily\bfseries\color{teal}#1}\enspace}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\RR}{\mathcal R}
\newcommand{\rot}{J}
\newcommand{\pairseq}{4,2,6,2,8,6,2,6,4,8,2,4,2,2,4}
\newcommand{\prior}[2]{\href{https://doi.org/10.5281/zenodo.#1}{#2}}
\begin{document}
\thispagestyle{first}
\vspace*{-27pt}
{\sffamily\bfseries\color{ink}\fontsize{20.5}{24}\selectfont
Simple Venn diagrams of six congruent rectangles\par}
\vspace{1pt}
{\sffamily\small Research directed by \textbf{Joshua Wicoff}, Independent Researcher\hfill
\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\par}
{\sffamily\small\color{quiet}OpenAI GPT models developed the construction and proofs.\hfill Awaiting independent human review\par}
\vspace{3pt}
{\color{teal}\hrule height 1pt}
\vspace{4pt}
Six \(460\times414\) rectangles with rational vertices form a simple Venn diagram. An exact polynomial certificate extends this \(10{:}9\) example to an interval of aspect ratios reaching arbitrarily close to one. Whether six congruent squares suffice is a separate question.

Six simple closed curves form a \emph{Venn diagram} if they meet only finitely often and each choice of strict interior or strict exterior gives a nonempty connected region. It is \emph{simple} if no three curves meet \cite{survey}. Write \(R\) for long side divided by short side. Let \(\RR\) consist of the ratios attainable by six congruent Euclidean rectangles in a simple Venn diagram, allowing squares.

\lead{Theorem} Every ratio in this interval admits a diagram with transverse crossings in side interiors.
\[
  \displaystyle\left(1,\frac{250000}{218671}\right]\subseteq\RR
  \qquad\text{and}\qquad \inf\RR=1 .
\]
{\centering\includegraphics[width=.90\linewidth]{figure.pdf}\par}
\vspace{1pt}
{\small\lead{Figure 1} The \(10{:}9\) diagram and its two smallest bounded faces. Dots mark exact witnesses. A mask sums the weights \(1,2,4,8,16,32\) of the containing rectangles A through F, respectively.\par}

\section{A rational example}
Let \(\rot(u,v)=(-v,u)\). Take \(d=230\), center \(O=(X,Y)\) and unit vectors
\[
 U=\frac{(d^2-T^2,\,2dT)}{d^2+T^2},\qquad V=\rot U .
\]
The corners are \(O\pm230U\pm207V\) with independent signs. The frames are orthonormal since\\
\((d^2-T^2)^2+(2dT)^2=(d^2+T^2)^2\). Thus all six rectangles are congruent.\par
{\centering\small
\begin{tabular*}{.83\linewidth}{@{\extracolsep{\fill}}crrrrrr@{}}
\toprule
 & A & B & C & D & E & F\\
\midrule
\(X\)& \(-151\)&19&80&22&\(-13\)&43\\
\(Y\)&34&6&\(-79\)&\(-3\)&\(-20\)&61\\
\(T\)&200&0&96&188&\(-174\)&\(-16\)\\
\bottomrule
\end{tabular*}\par}

\newpage
\section{One test for finite sides and connected regions}
Write a rectangle as the intersection of four closed half-planes. Rectangle \(k\), for \(k=0,\ldots,5\), owns sides \(4k,\ldots,4k+3\) with outward unit normals \(U,V,-U,-V\). For center projections \(a,b\) and half-lengths \(w,h\), the supports are
\[
 w+a,\quad h+b,\quad w-a,\quad h-b .
\]
A support may be negative. For side \(s\), write the inequality as \(z_s\cdot P\le f_s\), with \(z_s=c_s n_s\), \(n_s\) the unit normal, \(c_s>0\), and \(f_s=c_s H_s\) for support \(H_s\). On its line use \(P(\lambda)=H_s n_s+\lambda \rot n_s\). The adjacent sides give
\(-H_{\rm prev}\le\lambda\le H_{\rm next}\). The opposite side is automatically strict.

\lead{Clipping lemma} To intersect the side with a second solid rectangle, impose the two end bounds and the four foreign inequalities. Write
\[
 \Delta_{si}=\det(z_s,z_i),\qquad
 D_{sij}=\det\begin{pmatrix}z_s & f_s\\z_i & f_i\\z_j & f_j\end{pmatrix},
\]
with each \(z\) occupying two columns. A negative slope \(\Delta_{si}/c_s\) of \(z_i\cdot P(\lambda)\) gives a lower bound, a positive slope an upper bound. If line \(i\) cuts the line of \(s\) at \(\lambda_i\), Cramer's rule gives
\begin{equation}\label{eq:slack}
 f_j-z_j\cdot P(\lambda_i)=D_{sij}/\Delta_{si},\qquad
 \lambda_j-\lambda_i=c_s D_{sij}/(\Delta_{si}\Delta_{sj})
\end{equation}
whenever the respective denominators are nonzero.

For a lower bound \(i\) and upper bound \(j\), require \(\lambda_i<\lambda_j\) and strict slack in all four remaining constraints at both ends. Linearity gives precisely this interval. Each active foreign line has nonzero slope, and strictness in the other constraints puts its cut in both open sides. Retained corners are strictly inside the other rectangle. Certify emptiness by a foreign inequality strictly violated at both original ends, or a lower bound above an upper bound. Neither certificate permits an isolated contact or an overlap.

\lead{Faces} Test all \(24\cdot5=120\) clips. Require reciprocal reports of each crossing and strict order of the cuts on every side by \eqref{eq:slack}. A triple point would force a tie. At a crossing test each other owner by its four slacks. Four positive slacks give interior membership. One negative slack proves exterior membership. The two incident bits vary freely in the four open sectors, giving four realized masks.

When every pair crosses, the plane graph is connected. With 62 crossings and 24 corners it has
\[
 V=86,\qquad E=(4\cdot62+2\cdot24)/2=148,\qquad F=2-V+E=64 .
\]
Each complementary face has constant mask. If all 64 masks occur, each occupies exactly one face, including mask zero on the unbounded face. This proves connectedness.

\lead{The example} Set \(c_s=d^2+T^2\) for the data in Section~1. In order BA, CA, CB, DA, DB, DC, EA, EB, EC, ED, FA, FB, FC, FD, FE, the crossing counts are
\[
 (\pairseq).
\]
The sum is 62 and the sectors give all 64 masks, proving the claim for Figure~1.

\lead{Point witnesses} For each mask \(m=0,\ldots,63\), divide row \(m\) of \code{points10.json} by ten to obtain \(P_m\). For a rectangle put \(u=(P_m-O)\cdot U\), \(v=(P_m-O)\cdot V\). Form \(b=\min(230-|u|,207-|v|)\). Use \(b\) for interior and \(-b\) for exterior. All 384 margins exceed \(1/20\). For example, at \(P_{53}=(83.9,219.2)\), rectangle C gives
\[
  207-|v|=207-\frac{128543448}{621160}
  =\frac{4584}{77645},
\]
the least margin. Winding numbers check each atlas point against all 64 face boundaries.

\newpage
\section{Specifying the aspect ratio}
The supplement's \code{pieces.json} contains 33 records numbered 0 through 32. Each has 69 integers arranged as \([M,S,T,X]\), with one scale \(M\), a row \(S\), six rows \(T_i\), and ten rows \(X_\ell\), all indexed from zero. Read any row \([a,b,c,d]\) as
\begin{equation}\label{eq:compact}
 p(x)=a(1-x)^3+bx(1-x)^2+cx^2(1-x)+dx^3 .
\end{equation}
Equivalently, \(x=y/(1+y)\) converts \(a+by+cy^2+dy^3\) to \eqref{eq:compact} after division by \((1+y)^3\). Likewise \(M(1+y)^3\) becomes \(M\). Evaluating at \(x=1\) includes \(y=\infty\) via the last coefficient. Use \(0<x\le1\) on piece 0 and \(0\le x\le1\) on every later piece.

\lead{Placement} In the same scale for all six rectangles, use half-lengths \(M,S(x)\). Put
\[
 U_i=J^{e_i}\frac{(4M^2-T_i(x)^2,\,4MT_i(x))}{4M^2+T_i(x)^2},
 \quad V_i=JU_i,\qquad (e_i)=(1,0,1,1,3,0).
\]
Take \(O_0=0\) and \(O_i=X_{2i-2}(x)U_i+X_{2i-1}(x)V_i\) for \(1\le i\le5\).
The identity in Section~1 gives orthonormal frames. These \(X\)'s are projections on the rotated axes. Dividing all lengths and centers by \(M\) would give half-lengths \(1,r=S(x)/M\), so \(R=1/r\).

\lead{Coverage} For the row of \(S\) the integer tests give
\[
  M\ge a\ge b/3\ge c/3\ge d>0,\qquad a>d .
\]
The Bernstein coefficients of \(S\) are \(a,b/3,c/3,d\). The derivative is three times the quadratic Bernstein average of the successive differences, hence is negative for \(0<x<1\). On piece 0, \(r=1-x^2/250000\). Thus its range is \([249999/250000,1)\).

\begin{center}
{\small\sffamily\bfseries\color{ink}Table 1\quad Right endpoints \(N_j=10^{12}r_j(1)\). Set \(N_{-1}=10^{12}\).}\par
\vspace{2pt}
{\small\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}rr rr rr@{}}
\toprule
\(j\)& \(N_j\)& \(j\)& \(N_j\)& \(j\)& \(N_j\)\\
\midrule
0 & 999996000000 & 11 & 990998219223 & 22 & 938496000000 \\
1 & 999990039916 & 12 & 985730741205 & 23 & 932400000000 \\
2 & 999987914849 & 13 & 984774748443 & 24 & 924924000000 \\
3 & 999982190725 & 14 & 984058013009 & 25 & 915319000000 \\
4 & 999971081415 & 15 & 976967914270 & 26 & 911196000000 \\
5 & 999927992119 & 16 & 975778676694 & 27 & 904519000000 \\
6 & 999923708834 & 17 & 967600000000 & 28 & 895024000000 \\
7 & 999887573569 & 18 & 961584000000 & 29 & 889111000000 \\
8 & 999572498495 & 19 & 955479000000 & 30 & 883036000000 \\
9 & 998704208312 & 20 & 951600000000 & 31 & 876799000000 \\
10 & 995072752107 & 21 & 943831000000 & 32 & 874684000000 \\
\bottomrule
\end{tabular*}}
\end{center}
For \(j=1,\ldots,32\), the exact equality \(d_{j-1}M_j=a_jM_{j-1}\) gives \(10^{12}r_j(0)=N_{j-1}\). Choose \(j\) with \(N_j\le 10^{12}/R\le N_{j-1}\) and solve \(S(x)=M/R\). Both drawings at each seam pass. Ten normalized angle or center entries change on entering piece 1, none on entering pieces 2--17, and fifteen on entering each of pieces 18--32. Only the ratio must match.

The last piece has \(10^{12}r_{32}(x)=876799000000-2115000000x\). It gives \(R=8/7\) at \(x=1799/2115\). At \(x=1\) it gives \(r=874684/10^6=218671/250000\). Taking reciprocals reverses the inequalities and carries the closed end to the right.
\[
  \frac{218671}{250000}\le r<1
   \quad\Longleftrightarrow\quad
   1<R\le\frac{250000}{218671}.
\]

\newpage
\begingroup
\setlength{\parskip}{3.6pt plus .3pt minus .2pt}
\section{The exact certificate}
\lead{Signs on a whole piece} Store a degree-\(d\) homogeneous form as the coefficients of \(x^k(1-x)^{d-k}\) in increasing \(k\). Multiply by ordinary convolution. Retain zero coefficients and represent a constant \(M\) of degree three by \((M,3M,3M,M)\). In Section~3 use \(c_s=4M^2+T_i^2\) for a side of rectangle \(i\), homogenizing \(M\) as above. Both coordinates of \(z_s\) and \(c_s\) have degree 6. Using \(f_s=c_sH_s\) gives degrees 9, 12 and 21 for \(f_s,\Delta_{si},D_{sij}\), respectively.

A positive sign is certified if every coefficient is nonnegative, the last is positive and the first is positive whenever \(x=0\) is included. Indeed, in the interior every basis monomial is positive, and at either endpoint just one survives. For a negative sign negate the form. A failed test is undecided. For each clip, try a constraint violated at both ends and then all ordered lower and upper pairs from Section~2. Reject if no certificate succeeds. These tests suffice without subdivision.

\lead{Finite geometry} On every piece, 33 clips are empty and 87 have positive length, including four whole sides. The 124 foreign ends pair to give 62 crossings. The ordered cut lists on all 24 sides and the 86 vertex labels agree with the rational example. Each label records the other owners containing that vertex. At \(24\cdot5+62\cdot4=368\) foreign membership tests, 149 give inside and 219 outside. The crossing sectors realize all masks. Section~2 now proves the claimed interval, including both ends of every closed piece.

\lead{Line extensions} Among the \(33\cdot368\cdot4\) individual slack tests, 48 change sign between endpoints, 34 at corners and 14 at crossings. Each has a different, strictly violated side of the same rectangle throughout. For instance, on piece 4 at the crossing of sides 0 and 18, slack against 8 changes from positive to negative, but slack against 9 is always negative. The point stays outside C even at the zero of slack 8, where \(82908<2^{20}x<82909\). Each changing numerator has one coefficient sign variation. After division by \((1-x)^{21}\) the coefficients are in powers of \(y=x/(1-x)\). Descartes' rule and the endpoint signs give one interior zero per test.

\lead{Second check} In the original \(y\) coordinate, \code{lines.py} recovers the degree-12 and degree-21 determinants by exact interpolation at \(0,\ldots,12\) and \(0,\ldots,21\). All 240 foreign line pairs per piece have nonzero \(\Delta\). At their intersection check the six remaining inequalities of the two owners. For lines 0 and 8 on pieces 11, 18, 21--24 and 29, the sum of the scaled slacks against 3 and 9 is strictly negative, excluding a finite crossing. Every other pair has six positive slacks or a certified negative one.

\lead{Infimum} Since \(R\ge1\) by definition and piece 0 supplies \(R\downarrow1\), \(\inf\RR=1\). At \(x=0\), in units of \(M\), A is a square centered at the origin and the five others coincide at \((2,0)\), all of half-side one. These squares share an edge. The construction leaves the square case open and gives no upper bound on attainable ratios.

\lead{Replay} Run \code{python3 -B replay.py} in the \href{https://joshuawicoff.com/six-rectangles/}{supplement} with Python 3.10 or later. Only the standard library is needed. Rational samples test the code. Polynomial signs prove the interval.

\begin{center}
{\small\sffamily\bfseries\color{ink}Table 2\quad Proof and reproduction guide}\par
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Claim or test & Exact check & Replay evidence\\
\midrule
Rational example & \code{verify.py} and \code{segments.py} & \code{witnesses.csv}, \code{faces.json}\\
Coverage and endpoints & \code{seams} in \code{verify.py} & \code{pieces.csv}\\
Clips and line extensions & \code{verify.py} and \code{lines.py} & \code{common.json}, \code{extensions.csv}\\
Six-row construction & \code{short.py} and \code{verify.py} & \code{short.json}\\
Rejected perturbations & \code{controls.py} & Replay output\\
\bottomrule
\end{tabular*}}
\end{center}

\lead{Controls} A short half-length of 206 gives 64 faces but 58 masks. Moving only C to \((80,-78)\) in the original gives all masks in 66 faces, splitting 5 and 33. Adding \(Mx(1-x)^2\) to \(X_0\) on piece 32 preserves both endpoints but leaves 55 masks at \(x=1/2\).

\newpage
\endgroup
\pdfbookmark[1]{Appendix. A six-row construction near one}{appendix}
\section*{Appendix. A six-row construction near one}
Take \(0<t\le1/246\). These six rows, in ascending powers of \(t\), suffice for the infimum.\par
{\centering\small
\begin{tabular}{@{}clll@{}}
\toprule
&\(N\)&\(X\)&\(Y\)\\
\midrule
A & \(0\)& \(0\)& \(0\)\\
B & \(0,10\)& \(0,-1000,2410\)& \(0,1000,-6000\)\\
C & \(0,-35\)& \(0,-3500,17450\)& \(0,-3500,5100\)\\
D & \(0,-3\)& \(0,-300,1125\)& \(0,-300,1750\)\\
E & \(0,-3,1\)& \(0,2300\)& \(0,-300,910\)\\
F & \(0,-1\)& \(0,-100,1085,100\)& \(2000,-6900,9220,-28970\)\\
\bottomrule
\end{tabular}\par}
Put \(U=J^e(400-N^2,40N)/(400+N^2)\), taking \(e=0\) for A and B, and \(e=1\) otherwise. Set \(V=JU\), \(O=(XU+YV)/1000\). The half-lengths are \(1\) and \(1-t^2\), with the short direction \(U\) for B and E and \(V\) otherwise.

Scale the plane by 1000. Take \(c_s=400+N^2\) and \(p(t)=\sum p_jt^j\) equal to \(\Delta\) or \(D\), with \(d=8\) or 15 respectively. For \(x=246t\), the Section~4 coefficients of \(246^d p(x/246)\) are
\[
  C_k=\sum_{j=0}^k p_j\,246^{d-j}\binom{d-j}{k-j}\quad(0\le k\le d).
\]
Indeed, insert \((1-x+x)^{d-j}\) in term \(j\). After orienting \(p\) to have positive lowest nonzero coefficient, all \(C_k\ge0\) and \(C_d>0\). The 264 normal determinants, omitting the 12 opposite pairs, and all 2024 triple determinants have respective counts by order of vanishing \(0,1,2,3\) of
\((144,112,8,0)\) and \((924,737,312,51)\).

Apply \eqref{eq:slack} to the six remaining constraints at each foreign line pair. The counts in Section~2 order are \((6,6,4,8,8,6,4,4,2,2,4,2,2,2,2)\) and the sectors give all masks. Hence
\[
  1<R=\frac1{1-t^2}\le\frac{60516}{60515},\qquad t=\sqrt{1-1/R}.
\]
At zero A through E coincide and F shares an edge with them. Run \code{python3 -B short.py} with just \code{near.json}. For a cross-check, map the main example's ABCDEF to FACDBE and subtract one modulo four from the local side numbers of old E and F. All cut orders and vertex labels agree.

\pdfbookmark[1]{Earlier work and contributions}{credits}
\section*{Earlier work and contributions}
\small
Ruskey and Weston \cite{survey} list the six-rectangle question of Gr\"unbaum separately from the general question on congruent convex curves. They credit Jeremy Carroll with a six-triangle diagram. Seamons reports a simple diagram using rectangles of different sizes and aspect ratios \cite{rect}. His equilateral-triangle diagram uses different sizes. His congruent squares and congruent equilateral triangles realize all patterns but allow disconnected regions \cite{equil}. He also reports a simple diagram of congruent triangles and congruent convex \(k\)-gons for \(k\ge3\) by truncation \cite{tri}. Truncation need not give right angles. Here we prescribe rectangular shape and ratio. This comparison uses the survey and record abstracts. Priority remains open.

{\small Joshua Wicoff, Independent Researcher, directed the research and supplied the starting materials. AI systems developed the parameters, proofs, code, computations, text and figures. OpenAI GPT models also performed the mathematical and computational checks.\par}
{\small\sffamily\href{https://joshuawicoff.com/six-rectangles/}{Source, data and checksums}\enspace\textperiodcentered\enspace
Text and figures \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\enspace\textperiodcentered\enspace Original code under the MIT license\par}
\begingroup
\footnotesize
\pdfbookmark[1]{References}{references}
\renewcommand{\refname}{References}

\endgroup
\end{document}